\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\opt}{\mathrm{opt}}
\newcommand{\LI}{\mathrm{LININT}}

\title{Online Learning of Smooth Functions:\\ the Rate for Exponents Between One and Two}
\hypersetup{pdftitle={Online Learning of Smooth Functions: the Rate for Exponents Between One and Two},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A learner predicts the values of an unknown absolutely continuous function $f:[0,1]\to\R$ with $\int_0^1|f'|^q\le1$ at points that arrive one by one, and sees the true value after each prediction. The first value is free, and every later prediction $\hat y$ of a value $y$ costs $|\hat y-y|^p$. Let $\opt_p(\F_q)$ be the smallest total loss that a learner can guarantee. This quantity is known to be finite exactly when $p>1$ and $q>1$. We study its growth for $p=1+\delta$ and $q=1+\eps$ with $\delta,\eps\in(0,1)$. For $\eps\le\delta$ the rate $1/\eps$ is known from previous work. For $\delta<\eps$ the previous best bounds are an upper bound of order $1/\delta$ and a lower bound of order $\max(1/\eps,\delta^{-1/2})$. We prove the upper bound $19\,(\delta\eps)^{-1/2}$ and the lower bound $0.038\,(\delta\eps)^{-1/2}$ for all $\delta\le\eps$. To our knowledge these bounds are new for $\delta<\eps$ and give the first matching rate in this regime. Together with the known case this yields
\[
\opt_{1+\delta}(\F_{1+\eps})=\Theta\big((\eps\min(\delta,\eps))^{-1/2}\big)\qquad\text{for all }\delta,\eps\in(0,1).
\]
The upper bound is attained by linear interpolation between the known points, which therefore has the optimal rate for all $p,q\in(1,2)$. The lower bound comes from an adversary that halves all intervals of a dyadic grid and changes each slope by a factor $1\pm(\delta/\eps)^{1/2}$. For completeness we include short proofs of the bounds $8/\eps$ and $1/(32\eps)$ for the known rate.
\end{abstract}

\section{Introduction}

\paragraph{Model.}
For $q>1$ let $\F_q$ be the class of all absolutely continuous functions $f:[0,1]\to\R$ with
\[
J_q[f]:=\int_0^1|f'(x)|^q\,dx\ \le\ 1 .
\]
A learner knows $\F_q$ but not $f$. In trial $t=0,1,\dots,n$ it receives a point $x_t\in[0,1]$, predicts a value $\hat y_t\in\R$, and then sees the true value $f(x_t)$. Its loss is
\[
\sum_{t=1}^{n}|\hat y_t-f(x_t)|^p .
\]
Trial $0$ is free, because nothing is known about the additive constant of $f$ before the first value is seen. Let $\opt_p(\F_q)$ be the smallest loss that a learner can guarantee for all $f\in\F_q$, all numbers $n$ of trials and all sequences of points. A formal definition is given in Section~\ref{sec:prelim}.

The model is from~\cite{kl} and was studied further in~\cite{long,gz,xie}; see also the single-variable bounds of~\cite{gen}. The quantity $\opt_p(\F_q)$ is finite exactly when $p>1$ and $q>1$~\cite{xie}. The question considered here is how fast it grows as $p$ and $q$ approach $1$. We write
\[
p=1+\delta,\qquad q=1+\eps,\qquad \delta,\eps\in(0,1).
\]

\paragraph{Previous best bounds.}
Table~\ref{tab:prev} lists the bounds known before.
\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Range & Lower bound & Upper bound\\
\midrule
$p=1+\delta$, $q\ge2$ & $\Omega(\delta^{-1/2})$ \cite{gz,gen} & $O(\delta^{-1/2})$ \cite{gz,gen}; before that $O(1/\delta)$ \cite{kl}\\
$p=2$, $q=1+\eps$ & $\Omega(1/\eps)$ \cite{gz} & $1/\eps$ \cite{gz}\\
$\eps\le\delta$ & $\Omega(1/\eps)$ \cite[Theorem 2.2]{gz} & $6/\eps$ \cite{xie}\\
$\delta<\eps$ & $\Omega(\max(1/\eps,\delta^{-1/2}))$ \cite{gz,gen} & $6/\delta$ \cite{xie}\\
\bottomrule
\end{tabular}
\caption{Previous best bounds for $\opt_p(\F_q)$. In the last two rows $p=1+\delta$ and $q=1+\eps$. The lower bound in the last row combines Theorem 2.2 and Corollary 2.23 of~\cite{gz}; for the term $\delta^{-1/2}$ see also Corollary 2.5 of~\cite{gen}.}
\label{tab:prev}
\end{table}
Theorem 2.2 of~\cite{gz} states that
\begin{equation}\label{eq:gz}
\opt_p(\F_q)\ \ge\ \frac{q}{p\,2^p\,e\,(\ln 2)\,(q-1)}\qquad\text{for all }p>1\text{ and }q\in(1,2),
\end{equation}
with a bisection adversary in the spirit of~\cite{kl}. Together with the upper bound $O(1/\min(\delta,\eps))$ of~\cite{xie} it settles the order $1/\eps$ for $\eps\le\delta$. For $\delta<\eps$ the two sides in the last row of the table differ. This range belongs to the cases that are left open at the end of~\cite{gz}, and~\cite{xie} names bounds that match up to a constant factor as a natural next step. Theorem numbers of~\cite{xie} refer to the version in the conference proceedings.

\paragraph{Results.}
Let $\LI$ be the learner of~\cite{kl} that interpolates linearly between the known points, and let $L_p(\LI,\F_q)$ be its worst-case loss on $\F_q$.

\begin{theorem}[Upper bound]\label{thm:A}
If $0<\delta\le\eps<1$, then $L_{1+\delta}(\LI,\F_{1+\eps})\le19\,(\delta\eps)^{-1/2}$.
\end{theorem}

\begin{theorem}[Lower bound]\label{thm:B}
If $0<\delta\le\eps<1$, then $\opt_{1+\delta}(\F_{1+\eps})\ge0.038\,(\delta\eps)^{-1/2}$.
\end{theorem}

To our knowledge both theorems are new for $\delta<\eps$. For the other range we include short proofs of the known rate, to keep the paper self-contained.

\begin{theorem}[Lower bound of order $1/\eps$, known up to the constant~\cite{gz}]\label{thm:C}
For all $\delta,\eps\in(0,1)$ we have $\opt_{1+\delta}(\F_{1+\eps})\ge1/(32\eps)$.
\end{theorem}

\begin{theorem}[Upper bound of order $1/\eps$, known with constant $6$~\cite{xie}]\label{thm:D}
If $0<\eps\le\delta<1$, then $L_{1+\delta}(\LI,\F_{1+\eps})\le8/\eps$.
\end{theorem}

Since $\opt_p(\F_q)\le L_p(\LI,\F_q)$, the four theorems give the rate in the full range.

\begin{theorem}[Rate for exponents between one and two]\label{thm:main}
For all $\delta,\eps\in(0,1)$,
\[
\opt_{1+\delta}(\F_{1+\eps})\ =\ \Theta\big((\eps\min(\delta,\eps))^{-1/2}\big),
\]
with absolute constants, and linear interpolation attains this rate.
\end{theorem}

\paragraph{What is known and what is added.}
For $\eps\le\delta$ the rate $\Theta(1/\eps)$ is known: the upper bound is Theorem 2.8 of~\cite{xie}, and the lower bound is~\eqref{eq:gz}, which holds for every $\delta$ and has a better constant than Theorem~\ref{thm:C}. What is added here is the case $\delta<\eps$. The learner in Theorem~\ref{thm:A} is the same as in~\cite{kl,gz,xie}; the analysis is finer. In Theorem~\ref{thm:B} the new feature is the joint dependence on $\delta$ and $\eps$. For fixed $\eps$ and $\delta\to0$ the lower bound of order $\delta^{-1/2}$ is already in~\cite[Corollary 2.23]{gz} and~\cite[Corollary 2.5]{gen}, so there only the upper bound improves the order. The new lower bound improves the order when $\eps$ and $\delta/\eps$ both tend to $0$. When $\eps/\delta$ is bounded by a moderate constant, the bound~\eqref{eq:gz} can be numerically larger.

\paragraph{Ideas of the proofs.}
\emph{Upper bound.} A new point never lowers the energy $J_q$ of the interpolant, and the total energy is at most $1$. Let $c$ be the error in one step, $a$ the distance to the nearest known point and $m$ the current slope. If $|c|$ is large compared with $|m|a$, the energy grows by at least a constant times $\eps|c|^qa^{-\eps}$. The factor $a^{-\eps}$ matters: points that are far from all earlier points are rare, and the numbers of points at each distance scale give a sum that is controlled through the scales. If $|c|$ is small, the energy grows by at least a constant times $\eps c^2/(|m|^{2-q}a)$, and a second potential from~\cite{xie}, the variation of the interpolant weighted by the lengths of its pieces, controls the sum of the numbers $|m|a^{1+\eta}$. As in earlier proofs for this learner~\cite{gz,xie}, H\"older's inequality joins the bounds. When $|c|$ is small, the energy gives the factor $\eps^{-1/2}$, and the sums over slopes and distances give the factor $\delta^{-1/2}$. When $|c|$ is large, the energy gives a factor of order $1/\eps$ and the sum over the distance scales a factor of order $(\eps/\delta)^{1/2}$, with the same product.

\emph{Lower bound.} The adversary starts with a line and halves all intervals in about $1/\delta$ rounds. On an interval with slope $s$ the two halves receive the slopes $s(1+g)$ and $s(1-g)$, in the order that is worse for the learner, with $g=(\delta/\eps)^{1/2}$. One round multiplies the energy by at most $1+\eps g^2=1+\delta$, so $1/\delta$ rounds are affordable. Each round costs the learner at least a constant times $g^{1+\delta}$, and the sum is of order $g/\delta=(\delta\eps)^{-1/2}$. Adversaries that work on dyadic grids in stages are used in~\cite{long} and~\cite[Theorem 2.22]{gz}; here the change of slope is proportional to the current slope, with a factor that depends on both $\delta$ and $\eps$.

\paragraph{A related class.}
The preprint~\cite{gsw} treats the analogous classes on the whole real line, with restrictions on far queries. There the quantity is infinite for $p<q$~\cite[Theorem 4.8]{gsw}, and finite values are proved only for $p\ge q\ge2$. The quantity on $[0,1]$ is at most the one on the line~\cite[Observation 3.5]{gsw}, so these statements give no bound on $[0,1]$ for $p,q\in(1,2)$.

\paragraph{Organization.}
Section~\ref{sec:prelim} contains the definitions and four lemmas. Theorems~\ref{thm:A} and~\ref{thm:D} are proved in Section~\ref{sec:upper}, and Theorems~\ref{thm:B} and~\ref{thm:C} in Section~\ref{sec:lower}. Section~\ref{sec:cons} contains the proof of Theorem~\ref{thm:main} and consequences, and Section~\ref{sec:scope} the scope and open problems.

\section{Preliminaries and lemmas}\label{sec:prelim}

Throughout, $\delta,\eps\in(0,1)$, $p=1+\delta$ and $q=1+\eps$, and $\ln$ is the natural logarithm.

\paragraph{Game.}
A learner $A$ is a rule that maps the known pairs $(x_0,f(x_0)),\dots,(x_{t-1},f(x_{t-1}))$ and a new point $x_t$ to a prediction $\hat y_t\in\R$. For $f\in\F_q$ and a finite sequence $\sigma=(x_0,\dots,x_n)$ in $[0,1]$ let $L_p(A,f,\sigma)=\sum_{t=1}^n|\hat y_t-f(x_t)|^p$. Let $L_p(A,\F_q)$ be the supremum of $L_p(A,f,\sigma)$ over all $f\in\F_q$ and all finite $\sigma$, and let $\opt_p(\F_q)=\inf_AL_p(A,\F_q)$.

\paragraph{Interpolation.}
For a finite set $S$ of points $(u_1,v_1),\dots,(u_k,v_k)$ with $u_1<\dots<u_k$ in $[0,1]$ let $f_S:[0,1]\to\R$ be the function that is linear between neighbouring points, equal to $v_1$ to the left of $u_1$ and equal to $v_k$ to the right of $u_k$. The learner $\LI$ of~\cite{kl} predicts $\hat y_t=f_S(x_t)$ for $t\ge1$, where $S$ is the set of known points.

\medskip
The first lemma is standard~\cite{kl,gz}.

\begin{lemma}[Energy and range]\label{lem:energy}
Let $f:[0,1]\to\R$ be absolutely continuous and let $S=\{(u_1,v_1),\dots,(u_k,v_k)\}$, $u_1<\dots<u_k$, be a finite set of points on its graph.
\begin{enumerate}
\item[(i)] $J_q[f_S]=\sum_{i=1}^{k-1}(u_{i+1}-u_i)^{1-q}|v_{i+1}-v_i|^q\le J_q[f]$.
\item[(ii)] If $f\in\F_q$, then $|f(x)-f(y)|\le1$ for all $x,y\in[0,1]$, and $\sum_{i=1}^{k-1}|v_{i+1}-v_i|\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
On an interval of length $\ell$ on which $f$ changes by $w$, H\"older's inequality gives $|w|\le\int|f'|\le\ell^{1-1/q}(\int|f'|^q)^{1/q}$, with integrals over this interval. So $\int|f'|^q\ge\ell^{1-q}|w|^q$, and the right-hand side is the energy of the linear piece. Summing over the intervals proves (i). For (ii), both quantities are at most $\int_0^1|f'|\le J_q[f]^{1/q}\le1$.
\end{proof}

\paragraph{Notation for one step.}
Let $S$ be nonempty, let $x\in[0,1]$ be a point that is not the first coordinate of a point of $S$, and let $y$ be its value. Put $c=y-f_S(x)$; this is the error of $\LI$ up to sign. Let $a>0$ be the distance from $x$ to the nearest known point. If $x$ lies between two neighbouring known points, let $m$ be the slope of $f_S$ there; if $x$ lies outside the range of the known points, put $m=0$. Let $\Delta J=J_q[f_{S\cup\{(x,y)\}}]-J_q[f_S]$.

\medskip
The next lemma refines Lemma 2.3 of~\cite{xie} by the factor $a^{-\eps}$ in case (1), with a different constant.

\begin{lemma}[Energy gain]\label{lem:gain}
At least one of the following holds.
\begin{enumerate}
\item[(1)] $\Delta J\ge\dfrac\eps4\,|c|^q\,a^{-\eps}$.
\item[(2)] $m\ne0$ and $\Delta J\ge\dfrac\eps4\cdot\dfrac{c^2}{|m|^{2-q}\,a}$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $x$ is outside the range of the known points, one linear piece of length $a$ is added, on which the interpolant changes by $c$. So $\Delta J=|c|^qa^{1-q}=|c|^qa^{-\eps}$, and (1) holds.

Let $x$ lie between two neighbouring known points, at distances $a\le b$ from them. By reflection of $[0,1]$ we may assume that the nearer one is on the left. The new slopes are $m+c/a$ on the piece of length $a$ and $m-c/b$ on the piece of length $b$. If $m=0$, then $\Delta J=|c|^q(a^{1-q}+b^{1-q})\ge|c|^qa^{-\eps}$, and (1) holds.

Let $m\ne0$, $z=c/(ma)$ and $B=b/a\ge1$. Then $\Delta J=|m|^q\,a\,G$ with
\[
G=|1+z|^q+B\,|1-z/B|^q-1-B .
\]
The convex function $|\cdot|^q$ lies above its tangent at $1$, so $|1-z/B|^q\ge1-qz/B$ and
\[
G\ \ge\ \varphi(z):=|1+z|^q-1-qz .
\]
We have $\varphi(0)=\varphi'(0)=0$. The function $\varphi'$ is locally absolutely continuous with $\varphi''(t)=q(q-1)|1+t|^{q-2}$ for $t\ne-1$; the singularity at $t=-1$ is integrable, since $q-2>-1$. Hence
\[
\varphi(z)=q(q-1)\int_0^z(z-t)\,|1+t|^{q-2}\,dt .
\]
Since $q-2<0$, an upper bound $M$ for $|1+t|$ on the range of integration gives
\[
\varphi(z)\ \ge\ \frac{q(q-1)}2\,z^2M^{q-2}\ \ge\ \frac\eps2\,z^2M^{q-2}.
\]
We use this in four cases.
\begin{itemize}
\item $0\le z\le1$: $M=2$ and $2^{q-2}\ge\frac12$, so $\varphi(z)\ge\frac\eps4z^2$.
\item $z\ge1$: $M=1+z\le2z$, so $\varphi(z)\ge\frac\eps2z^2\,2^{q-2}z^{q-2}\ge\frac\eps4z^q$.
\item $-1\le z\le0$: $M=1$, so $\varphi(z)\ge\frac\eps2z^2$.
\item $z\le-1$: $M=|z|$, since $|1+t|\le\max(1,|z|-1)\le|z|$ for $z\le t\le0$. So $\varphi(z)\ge\frac\eps2|z|^q$.
\end{itemize}
If $|z|\ge1$, then $\Delta J\ge|m|^qa\cdot\frac\eps4\cdot\frac{|c|^q}{(|m|a)^q}=\frac\eps4|c|^qa^{-\eps}$, which is (1). If $|z|\le1$, then $\Delta J\ge|m|^qa\cdot\frac\eps4\cdot\frac{c^2}{m^2a^2}=\frac\eps4\cdot\frac{c^2}{|m|^{2-q}a}$, which is (2).
\end{proof}

\paragraph{Notation for a sequence.}
Let $x_0,\dots,x_n$ be distinct points of $[0,1]$ and let $f\in\F_q$. For $1\le i\le n$ let $c_i$, $m_i$ and $d_i$ be the values of $c$, $m$ and $a$ when $x_i$ is added to the points $x_0,\dots,x_{i-1}$ with their values under $f$. So $d_i=\min_{j<i}|x_i-x_j|\le1$.

\begin{lemma}[Distances]\label{lem:dist}
For every $\kappa>0$, $\displaystyle\sum_{i=1}^nd_i^{\,1+\kappa}\le4+\frac6\kappa$.
\end{lemma}

\begin{proof}
For $j\ge0$ let $I_j$ be the set of all $i$ with $2^{-j-1}<d_i\le2^{-j}$. Two points $x_i,x_{i'}$ with $i<i'$ in $I_j$ satisfy $|x_i-x_{i'}|\ge d_{i'}>2^{-j-1}$. So $I_j$ has at most $2^{j+1}+1\le2^{j+2}$ elements, and
\[
\sum_{i=1}^nd_i^{\,1+\kappa}\ \le\ \sum_{j\ge0}2^{j+2}\,2^{-j(1+\kappa)}\ =\ \frac4{1-2^{-\kappa}} .
\]
With $u=\kappa\ln2$, the inequality $e^u\ge1+u$ gives $1/(1-e^{-u})\le1+1/u$. So the sum is at most $4+4/(\kappa\ln2)\le4+6/\kappa$.
\end{proof}

The next lemma is Lemma 2.5 of~\cite{xie} with exponent $1+\eta$, and the function $H_S$ in the proof is the potential from there. We include a short proof to keep the paper self-contained.

\begin{lemma}[Slopes]\label{lem:slopes}
For every $\eta>0$, including $\eta>1$, $\displaystyle\sum_{i=1}^n|m_i|\,d_i^{\,1+\eta}\le\frac1\eta$. Moreover, $|m_i|\,d_i\le1$ for every $i$.
\end{lemma}

\begin{proof}
If $m_i\ne0$, then $x_i$ lies in a gap of some length $\ell\ge d_i$ between known points, and $|m_i|\ell$ is the absolute difference of two values of $f$. By Lemma~\ref{lem:energy}(ii) it is at most $1$. This is the last claim.

For a finite set $S=\{(u_1,v_1),\dots,(u_k,v_k)\}$ with $u_1<\dots<u_k$ let
\[
H_S=\sum_{i=1}^{k-1}|v_{i+1}-v_i|\,\big(1-(u_{i+1}-u_i)^\eta\big),
\]
with $H_S=0$ for a single point. All factors $1-(u_{i+1}-u_i)^\eta$ are in $[0,1]$, so $0\le H_S\le\sum_i|v_{i+1}-v_i|\le1$ for points on the graph of $f$, by Lemma~\ref{lem:energy}(ii). We show that adding a point raises $H_S$ by at least $\eta\,|m|\,a^{1+\eta}$, in the notation for one step. Summing over all steps then gives the claim.

If $x$ is outside the range of the known points, a nonnegative term is added and $m=0$.

Let $x$ lie between neighbours with values $v$ and $v'$, at distances $a\le b$, and let $\ell=a+b$, so $|v'-v|=|m|\ell$. The new value $y$ enters through $|y-v|\,w+|v'-y|\,w'$ with weights $w,w'\ge0$, which are $1-a^\eta$ and $1-b^\eta$ in some order. This is a convex, piecewise linear function of $y$ with breakpoints $v$ and $v'$, and it does not decrease as $y$ moves away from the interval between them. So its minimum is attained at $y=v$ or $y=v'$. At these points its values are $|m|\ell(1-b^\eta)$ and $|m|\ell(1-a^\eta)$, in some order, and the first one is the smaller. The old term is $|m|\ell(1-\ell^\eta)$. So the increase of $H_S$ is at least $|m|\ell(\ell^\eta-b^\eta)$. With $t=a/\ell\in(0,\frac12]$ this equals $|m|\,\ell^{1+\eta}\,(1-(1-t)^\eta)$, and it remains to show that
\[
1-(1-t)^\eta\ \ge\ \eta\,t^{1+\eta}.
\]
If $\eta\le1$, Bernoulli's inequality $(1-t)^\eta\le1-\eta t$ gives $1-(1-t)^\eta\ge\eta t\ge\eta t^{1+\eta}$. If $\eta\ge1$, then $(1-t)^\eta\le1-t$ gives $1-(1-t)^\eta\ge t$. Moreover $\eta t^\eta\le\eta2^{-\eta}\le1/(e\ln2)<0.54$, since $\eta2^{-\eta}$ is largest at $\eta=1/\ln2$. So $t\ge\eta t^{1+\eta}$.
\end{proof}

\section{Upper bounds}\label{sec:upper}

Fix $f\in\F_q$ and a sequence $\sigma$. A repeated point costs $\LI$ nothing and changes nothing, so we may assume that the points $x_0,\dots,x_n$ are distinct. The loss of $\LI$ is $\sum_{i=1}^n|c_i|^p$.

We say that $i$ is of \emph{type 1} if case (1) of Lemma~\ref{lem:gain} holds for step $i$, and of \emph{type 2} otherwise. Let $I_1$ and $I_2$ be the sets of indices of the two types. The energy of the interpolant of a single point is $0$, all energy gains are nonnegative by Lemma~\ref{lem:gain}, and the final energy is at most $J_q[f]\le1$ by Lemma~\ref{lem:energy}(i). So
\begin{equation}\label{eq:budget}
\sum_{i\in I_1}|c_i|^q\,d_i^{-\eps}\ \le\ \frac4\eps,\qquad
\sum_{i\in I_2}\frac{c_i^2}{|m_i|^{2-q}\,d_i}\ \le\ \frac4\eps,
\end{equation}
and $m_i\ne0$ for all $i\in I_2$.

\paragraph{A common step for type 2.}
Put
\[
s=\frac p{2-p}=\frac{1+\delta}{1-\delta},\qquad r=(2-q)\,s=(1-\eps)\,s>0,\qquad T=\sum_{i\in I_2}|m_i|^r\,d_i^{\,s}.
\]
For $i\in I_2$ write
\[
|c_i|^p=\Big(\frac{c_i^2}{|m_i|^{2-q}d_i}\Big)^{p/2}\big(|m_i|^{2-q}d_i\big)^{p/2}.
\]
H\"older's inequality with the exponents $2/p$ and $2/(2-p)$, together with~\eqref{eq:budget}, gives
\begin{equation}\label{eq:type2}
\sum_{i\in I_2}|c_i|^p\ \le\ \Big(\frac4\eps\Big)^{(1+\delta)/2}\,T^{(1-\delta)/2}.
\end{equation}
Note that $s-r=\eps s\ge\eps$. If $r\ge1$, then $|m_i|d_i\le1$ from Lemma~\ref{lem:slopes} gives
\[
|m_i|^rd_i^{\,s}=(|m_i|d_i)^{r-1}\,|m_i|\,d_i^{\,1+s-r}\ \le\ |m_i|\,d_i^{\,1+\eps s},
\]
and Lemma~\ref{lem:slopes} with $\eta=\eps s$ gives
\begin{equation}\label{eq:rbig}
T\ \le\ \frac1{\eps s}\ \le\ \frac1\eps\qquad\text{if }r\ge1 .
\end{equation}
The exponent $\eps s$ may exceed $1$; Lemma~\ref{lem:slopes} covers this case.

\subsection{Proof of Theorem~\ref{thm:A}}

Let $\delta\le\eps$.

\paragraph{Type 1.}
If $\delta=\eps$, then $p=q$, and $d_i\le1$ and~\eqref{eq:budget} give $\sum_{i\in I_1}|c_i|^p\le4/\eps=4(\delta\eps)^{-1/2}$.

If $\delta<\eps$, write $|c_i|^p=(|c_i|^qd_i^{-\eps})^{p/q}\,d_i^{\,\eps p/q}$. H\"older's inequality with the exponents $q/p$ and $q/(q-p)$ gives
\[
\sum_{i\in I_1}|c_i|^p\ \le\ \Big(\frac4\eps\Big)^{p/q}\Big(\sum_{i=1}^nd_i^{\,1+\kappa}\Big)^{(q-p)/q},\qquad
1+\kappa=\frac{\eps p}{q-p}=\frac{\eps(1+\delta)}{\eps-\delta},
\]
so $\kappa=\delta(1+\eps)/(\eps-\delta)>0$. By Lemma~\ref{lem:dist} the inner sum is at most
\[
4+\frac{6(\eps-\delta)}{\delta(1+\eps)}\ \le\ 4+\frac{6\eps}\delta\ \le\ \frac{10\,\eps}\delta .
\]
The last number is at least $1$, and the outer exponent is $(\eps-\delta)/(1+\eps)\le\frac12$. Also $(4/\eps)^{p/q}\le4/\eps$, because $4/\eps\ge1$ and $p\le q$. Hence
\begin{equation}\label{eq:t1}
\sum_{i\in I_1}|c_i|^p\ \le\ \frac4\eps\Big(\frac{10\,\eps}\delta\Big)^{1/2}=\ 4\sqrt{10}\,(\delta\eps)^{-1/2}.
\end{equation}
This bound also holds for $\delta=\eps$.

\paragraph{Type 2.}
We show that $T\le10/\delta$. If $r\ge1$, this follows from~\eqref{eq:rbig}, since $1/\eps\le1/\delta$.

Let $r<1$. Put $\eta=(s-1)/2=\delta/(1-\delta)\ge\delta$, so that $s=1+2\eta$. Write
\[
|m_i|^rd_i^{\,s}=\big(|m_i|\,d_i^{\,1+\eta}\big)^r\,d_i^{\,s-(1+\eta)r}.
\]
H\"older's inequality with the exponents $1/r$ and $1/(1-r)$, together with Lemma~\ref{lem:slopes}, gives
\[
T\ \le\ \Big(\frac1\eta\Big)^r\Big(\sum_{i=1}^nd_i^{\,\tau}\Big)^{1-r},\qquad \tau=\frac{s-(1+\eta)r}{1-r}.
\]
Here
\[
\tau-1=\frac{2\eta-\eta r}{1-r}=\eta\,\frac{2-r}{1-r}\ \ge\ 2\eta\ \ge\ 2\delta .
\]
By Lemma~\ref{lem:dist} with $\kappa=\tau-1$, $\sum_id_i^{\,\tau}\le4+6/(2\delta)\le10/\delta$. Since $1/\eta\le1/\delta$, we get $T\le(1/\delta)^r(10/\delta)^{1-r}\le10/\delta$.

Now~\eqref{eq:type2} gives
\begin{align*}
\sum_{i\in I_2}|c_i|^p\ &\le\ \Big(\frac4\eps\Big)^{(1+\delta)/2}\Big(\frac{10}\delta\Big)^{(1-\delta)/2}\\
&=\ 4^{(1+\delta)/2}\,10^{(1-\delta)/2}\,\Big(\frac\delta\eps\Big)^{\delta/2}(\delta\eps)^{-1/2}\ \le\ \sqrt{40}\,(\delta\eps)^{-1/2},
\end{align*}
because $4^{\delta/2}\le10^{\delta/2}$ and $\delta\le\eps$.

\paragraph{Sum.}
Adding~\eqref{eq:t1} and the last bound, and using $4\sqrt{10}+\sqrt{40}=6\sqrt{10}<18.98$, we see that the loss is at most $19\,(\delta\eps)^{-1/2}$. The bound does not depend on $f$, $\sigma$ or $n$. This proves Theorem~\ref{thm:A}. \qed

\subsection{Proof of Theorem~\ref{thm:D}}

First let $\delta=\eps$, that is, $p=q$. Type 1 costs at most $4/\eps$, as in the proof of Theorem~\ref{thm:A}. For type 2 we have $s=(1+\eps)/(1-\eps)$ and $r=(1-\eps)s=1+\eps>1$, so $T\le1/\eps$ by~\eqref{eq:rbig}. Then~\eqref{eq:type2} gives
\[
\sum_{i\in I_2}|c_i|^q\ \le\ \Big(\frac4\eps\Big)^{(1+\eps)/2}\Big(\frac1\eps\Big)^{(1-\eps)/2}=\ \frac{4^{(1+\eps)/2}}\eps\ \le\ \frac4\eps .
\]
So $\sum_i|c_i|^{1+\eps}\le8/\eps$ for every $f\in\F_q$ and every $\sigma$.

Now let $\eps\le\delta$. A prediction of $\LI$ lies between the smallest and the largest known value of $f$. By Lemma~\ref{lem:energy}(ii) any two values of $f$ differ by at most $1$, so $|c_i|\le1$ and $|c_i|^{1+\delta}\le|c_i|^{1+\eps}$. Hence the loss is at most $8/\eps$. \qed

\section{Lower bounds}\label{sec:lower}

\paragraph{Adaptive answers.}
In both proofs the values are chosen during the game, depending on the predictions of a fixed learner $A$. At the end, the interpolant $f$ of all revealed points is a function in $\F_q$ that has all revealed values. The predictions of $A$ are determined by the revealed pairs, so the same predictions occur when $A$ plays against this fixed $f$ and the fixed sequence $\sigma$ of points. So the loss that is forced in the game is a lower bound for $L_p(A,\F_q)$.

We also use the following simple fact: if a prediction $\hat y$ is followed by one of two possible values at distance $2w$ from each other, then one of them has distance at least $w$ from $\hat y$.

\subsection{Proof of Theorem~\ref{thm:B}}

Let $\delta\le\eps$, and put
\[
k=\lfloor1/\delta\rfloor,\qquad g=(\delta/\eps)^{1/2}\le1,\qquad \lambda=e^{-1/q}.
\]

\paragraph{Strategy.}
Reveal $f(0)=0$ in trial $0$ and then $f(1)=\lambda$. At the start of round $j\in\{1,\dots,k\}$ there are $2^{j-1}$ intervals of length $2^{-(j-1)}$ between neighbouring known points. Ask for the midpoint of each of them. If the interval has slope $s\ge0$, the answer is the value of the linear interpolation at the midpoint, plus or minus $g\,s\,2^{-j}$, with the sign that gives the larger error. The error is at least $g\,s\,2^{-j}$. The two halves have length $2^{-j}$, so their slopes are $s(1+g)$ and $s(1-g)$ in some order. Both are nonnegative, so the strategy can continue.

\paragraph{The function is in the class.}
Whatever the signs are, round $j$ multiplies the mean of the $q$-th power of the slope over $[0,1]$ by
\[
\frac{(1+g)^q+(1-g)^q}2=1+\sum_{i\ge1}\binom q{2i}g^{2i},\qquad \binom q{2i}=\frac{q(q-1)(q-2)\cdots(q-2i+1)}{(2i)!}.
\]
For $1<q<2$ the factors $q$ and $q-1$ are positive and the other $2i-2$ factors are negative, so $\binom q{2i}\ge0$. For $g=1$ the left-hand side is $2^{q-1}$, so $\sum_{i\ge1}\binom q{2i}=2^\eps-1\le\eps$ by convexity of $\eps\mapsto2^\eps$ on $[0,1]$. Since $g^{2i}\le g^2$, the factor is at most $1+\eps g^2=1+\delta$. At the end
\[
J_q[f]\ \le\ \lambda^q(1+\delta)^k\ \le\ e^{-1}e^{\delta k}\ \le\ 1 .
\]

\paragraph{The loss.}
In each round the mean slope over $[0,1]$ stays equal to $\lambda$. The function $s\mapsto s^p$ is convex on $[0,\infty)$, so by Jensen's inequality the loss in round $j$ is at least
\[
2^{j-1}\,\big(g\,\lambda\,2^{-j}\big)^p=\tfrac12\,g^p\lambda^p\,2^{-j\delta}\ \ge\ \tfrac14\,g^p\lambda^p ,
\]
because $j\delta\le k\delta\le1$. Since $k\ge1/(2\delta)$, the total loss is at least $g^p\lambda^p/(8\delta)$. Here $\lambda^p=e^{-p/q}\ge e^{-1}$, since $p\le q$. Moreover
\[
\frac{g^p}\delta=\frac1\delta\Big(\frac\delta\eps\Big)^{(1+\delta)/2}=\Big(\frac\delta\eps\Big)^{\delta/2}(\delta\eps)^{-1/2},\qquad
\Big(\frac\delta\eps\Big)^{\delta/2}\ge\ \delta^{\delta/2}\ \ge\ e^{-1/(2e)}\ >\ 0.83,
\]
since $\delta\ln\delta\ge-1/e$. So the loss is at least $\frac{0.83}{8e}(\delta\eps)^{-1/2}\ge0.038\,(\delta\eps)^{-1/2}$. The learner $A$ was arbitrary, which proves Theorem~\ref{thm:B}. \qed

\subsection{Proof of Theorem~\ref{thm:C}}

The adversary is a bisection adversary, as in Theorem 2.2 of~\cite{gz}. Let $\delta,\eps\in(0,1)$ be arbitrary, and put $k=\lfloor1/\eps\rfloor$ and $h=2^{-k\eps/q}$. Since $k\eps\le1$, we have $h\ge2^{-1/q}\ge\frac12$.

\paragraph{Strategy.}
Reveal $f(0)=0$ in trial $0$ and then $f(1)=h$. Keep an interval $[\alpha,\beta]$ with $f(\alpha)=0$ and $f(\beta)=h$, at first $[0,1]$. In each of $k$ rounds ask for the midpoint of $[\alpha,\beta]$ and answer $0$ or $h$, whichever gives the larger error. The error is at least $h/2$. If the answer is $0$, continue with the right half, otherwise with the left half.

\paragraph{The function is in the class.}
After $k$ rounds the interpolant rises from $0$ to $h$ on one interval of length $2^{-k}$ and is constant elsewhere. So $J_q[f]=h^q(2^{-k})^{1-q}=h^q2^{k\eps}=1$.

\paragraph{The loss.}
It is at least $k(h/2)^p\ge\frac1{2\eps}\,4^{-p}\ge\frac1{32\eps}$, since $k\ge1/(2\eps)$, $h\ge\frac12$ and $p<2$. \qed

\begin{remark}[Randomized learners]
Theorems~\ref{thm:B} and~\ref{thm:C} also hold for the expected loss of a randomized learner. Choose the signs in the proof of Theorem~\ref{thm:B}, or the answers $0$ and $h$ in the proof of Theorem~\ref{thm:C}, by independent fair coin flips. The function is then in the class for every outcome. If the value $y$ is one of two equally likely numbers at distance $2w$, then the expected value of $|\hat y-y|^p$ is at least $w^p$ by convexity of $|\cdot|^p$, whatever $\hat y$ is. So the bounds hold on average over the functions, and hence for at least one pair of a function and a sequence of points.
\end{remark}

\section{The rate in the full range and consequences}\label{sec:cons}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $\delta\le\eps$, then $(\eps\min(\delta,\eps))^{-1/2}=(\delta\eps)^{-1/2}$, and Theorems~\ref{thm:A} and~\ref{thm:B} give
\[
0.038\,(\delta\eps)^{-1/2}\ \le\ \opt_{1+\delta}(\F_{1+\eps})\ \le\ L_{1+\delta}(\LI,\F_{1+\eps})\ \le\ 19\,(\delta\eps)^{-1/2}.
\]
If $\eps\le\delta$, then $(\eps\min(\delta,\eps))^{-1/2}=1/\eps$, and Theorems~\ref{thm:C} and~\ref{thm:D} give
\[
\frac1{32\,\eps}\ \le\ \opt_{1+\delta}(\F_{1+\eps})\ \le\ L_{1+\delta}(\LI,\F_{1+\eps})\ \le\ \frac8\eps .\qedhere
\]
\end{proof}

\paragraph{Agreement with the known boundary cases.}
At $\delta=\eps$ both cases give the order $1/\eps$. As $q$ tends to $2$, that is, $\eps\to1$, the rate becomes $\delta^{-1/2}$, in agreement with the known rate for $q\ge2$~\cite{gz,gen}. As $p$ tends to $2$ it becomes $1/\eps$, in agreement with the known rate for $p=2$~\cite{gz}.

\paragraph{Comparison with the previous bounds.}
For $\delta<\eps$ the upper bound of order $1/\delta$ is replaced by $(\delta\eps)^{-1/2}$, which is smaller by the factor $(\delta/\eps)^{1/2}$ up to constants. The rate $(\delta\eps)^{-1/2}$ is the geometric mean of $1/\delta$ and $1/\eps$. It exceeds the previous lower bound $\max(1/\eps,\delta^{-1/2})$ by the factor $\min((\eps/\delta)^{1/2},\eps^{-1/2})$, up to constants.

\paragraph{Polynomials.}
By Theorem 1.3 of~\cite{xie}, polynomials in $\F_q$ are as hard to learn as all of $\F_q$. So the rate of Theorem~\ref{thm:main} also holds for the class of polynomials in $\F_{1+\eps}$.

\paragraph{Numerical checks.}
The inequalities of Lemmas~\ref{lem:gain} and~\ref{lem:slopes} and the constants in Theorems~\ref{thm:A} to~\ref{thm:D} were checked by a script in floating-point arithmetic, on random samples and on a grid. For example, the constant $\frac14$ in Lemma~\ref{lem:gain} is compared with a smallest observed ratio of about $0.390$ over $400{,}000$ random points. The two adversaries of Section~\ref{sec:lower} were also simulated against several simple learners, and linear interpolation was simulated against these adversaries and against random functions. All observed values agree with the bounds. The proofs do not depend on these checks.

\section{Scope and open problems}\label{sec:scope}

The class is the unit ball of the seminorm $\|f'\|_q$ on $[0,1]$. All revealed values are exact values of one function in the class. The bounds do not depend on the number of trials, and trial $0$ is free. We mention some questions that are not answered here.

\begin{itemize}
\item \emph{Sharp constants.} The constants in Theorems~\ref{thm:A} to~\ref{thm:D} are explicit but not optimized. The sharp constants are open.
\item \emph{The range $p\ge2$.} This range is not treated here. For $q>1$ and $p\ge2+1/(q-1)$ the value $\opt_p(\F_q)$ is exactly $1$~\cite{gz}. For $2\le p<2+1/(q-1)$ and $q\in(1,2)$ the exact value is not determined here; by~\eqref{eq:gz} it is larger than $1$ when $p$ is fixed and $q$ is close to $1$.
\item \emph{Noisy feedback.} A model in which a bounded number of answers may be incorrect is studied in~\cite{xie}. We do not know how the rate for $p,q\in(1,2)$ changes when the revealed values are perturbed.
\item \emph{Several variables.} The proofs use the order of the real line, and functions of several variables are not covered.
\end{itemize}

\section*{Use of AI}

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{xie} W.~Xie. Worst-case error bounds for online learning of smooth functions. \emph{Conference on Learning Theory (COLT 2026)}, Proceedings of Machine Learning Research 336, 6858-6884, 2026. arXiv:2502.16388.
\bibitem{gz} J.~Geneson, E.~Zhou. Online learning of smooth functions. \emph{Theoretical Computer Science} 979, 114203, 2023. arXiv:2301.01434.
\bibitem{kl} D.~Kimber, P.~M.~Long. On-line learning of smooth functions of a single variable. \emph{Theoretical Computer Science} 148, 141-156, 1995.
\bibitem{long} P.~M.~Long. Improved bounds about on-line learning of smooth functions of a single variable. \emph{Theoretical Computer Science} 241, 25-35, 2000.
\bibitem{gen} J.~Geneson. Sharper bounds for online learning of smooth functions of a single variable. arXiv:2105.14648, 2021.
\bibitem{gsw} J.~Geneson, K.~Singh, A.~Wang. Online learning of smooth functions on $\mathbb{R}$. arXiv:2604.03525, 2026.
\end{thebibliography}
\end{document}